\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Sets with prescribed intersections with all algebraic hypersurfaces},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cc}{\mathfrak c}
\newcommand{\Pd}{\mathcal P}
\newcommand{\F}{\mathcal F}
\newcommand{\Res}{\operatorname{Res}}

\begin{document}
\title[Prescribed intersections with hypersurfaces]{Sets with prescribed intersections with all algebraic hypersurfaces}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematical arguments, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex developed the initial planar constructions for minimal intersection numbers, translates and distances realized twice.
Anthropic's Claude introduced the regularity condition, extended the results to hypersurfaces and variable counts, and wrote the first manuscript.
Codex reviewed and revised the proofs, added the extension criterion and the cubic example, and generalized the optimality and distance results.
Both systems searched the literature.
The proofs have not been independently refereed.}

\begin{abstract}
    Put $N_e=\binom{n+e}{n}$ for $n\ge2$.
    For every irreducible real algebraic hypersurface $C$ of degree $e$ with a smooth real point, prescribe a cardinal $q(C)$ between $N_e-1$ and $2^{\aleph_0}$.
    There is a set in $\mathbb R^n$ meeting each $C$ in exactly $q(C)$ points, simultaneously for all degrees.
    For nonzero cardinals depending only on the degree these bounds are necessary and sufficient.
    In the plane the bound improves on the one obtained from the theorem of Bagemihl and Erdős starting with cubics, where it gives nine points instead of ten.
    At the minimum we characterize the sets of size less than the continuum that extend to a solution by independence of polynomial evaluations.
    We also obtain partitions into translates and partitions with independently prescribed counts in each part.
    The latter construction works over any infinite field under a covering condition on the hypersurfaces.
    In a variant in $\mathbb R^n$ we prescribe the number of pairs realizing each positive distance and the way they share endpoints.
    The sharp constant lower bound for intersections with spheres centered outside the set is then $n+1$ when spheres centered in the set contain at most two of its points.
\end{abstract}

\maketitle

\section{Introduction}

In 1914 Mazurkiewicz constructed a subset of the plane which meets every line in exactly two points \cite{Ma1914}.
Sierpi\'nski \cite{Si1953} and Bagemihl and Erd\H{o}s \cite{BaEr1954} showed that the number of points on each line $s$ can be prescribed as an arbitrary cardinal $q_s$ with $2\le q_s\le2^{\aleph_0}$.
We consider all algebraic curves, and all algebraic hypersurfaces in higher dimensions, at the same time.

Here is how the general theorem of Bagemihl and Erd\H{o}s applies in the real plane.
By B\'ezout's theorem two distinct irreducible curves of degree $e$ have at most $e^2$ points in common.
Thus $e^2+1$ points determine at most one such curve.
For any set of fewer than continuum many points, fewer than continuum many curves of all degrees can contain this many of its points for their respective degrees.
Indeed, one need only count finite subsets.
Also, removing fewer than continuum many other curves from a curve with infinitely many real points leaves continuum many points, by Lemma \ref{lem:large} below and finiteness of pairwise intersections.
Thus \cite[Theorem~1]{BaEr1954} gives a single set with prescribed intersection numbers $q(C)$ on all these curves, provided that $e^2+1\le q(C)\le2^{\aleph_0}$ for each curve $C$ of degree $e$.
On the other hand, through any $e(e+3)/2$ points there passes a curve of degree at most $e$, so one may hope for the bound
$$
    q(C)\ge\frac{e(e+3)}2 .
$$
For lines and conics both bounds coincide, with the values $2$ and $5$.
For cubics they are $10$ and $9$, and then the gap grows.
Nine points can lie on a whole pencil of irreducible cubics, even if no three are collinear and no six lie on a conic.
In fact, such a configuration can prevent the addition of even one more point, as we show in Section~\ref{sec:optimal}.
In higher dimensions even two distinct hyperplanes can have infinitely many points in common.
We attain the interpolation bound in every dimension and prove its optimality for counts depending only on the degree over the reals and over algebraically closed fields.

\subsection{Main results}
Let $K$ be an infinite field and $n\ge2$.
Let $\Pd_d$ be the space of polynomials in $K[x_1,\dots,x_n]$ of degree at most $d$, and let
$$
    N_d=\dim\Pd_d=\binom{n+d}{n}.
$$
We call a Borel subset of $\R^n$ \emph{substantial} if it has positive Lebesgue measure or is not meager.
For a polynomial $f$ let $Z(f)$ be its set of zeros in $K^n$.
A \emph{hypersurface} $C$ of degree $e\ge1$ is given by an irreducible polynomial $c\in K[x_1,\dots,x_n]$ of degree $e$, determined up to a scalar factor.
We write $C$ also for the set $Z(c)$, and we say that $C$ divides $f$ if $c$ divides $f$.

\begin{definition}
    A hypersurface $C$ is \emph{large} if $C$ is not covered by the sets $Z(f)$, $f\in\F$, for any family $\F$ of fewer than $|K|$ polynomials which are not divisible by $C$.
\end{definition}

Large hypersurfaces are determined by their sets of points.
Lemma \ref{lem:large} shows that the notion is a familiar one in the main cases.
If $K$ is algebraically closed, then all hypersurfaces are large.
If $K=\R$, then $C$ is large if and only if the gradient of $c$ does not vanish at some point of $C$.
In the plane $C$ is large if and only if $|C|=|K|$.
Thus over $\R$ we exclude, for example, the curves $x^2+y^2=0$ and $x^2+y^2+1=0$.

\begin{theorem}\label{thm:main}
    Let $I$ be a set with $|I|=|K|$.
    For each $i\in I$ and each large hypersurface $C$ let $q_i(C)$ be a cardinal with
    \begin{equation}\label{eq:q}
        N_e-1\le q_i(C)\le|K|,\qquad e=\deg C .
    \end{equation}
    Then there is a partition $K^n=\bigsqcup_{i\in I}A_i$ such that $|A_i\cap C|=q_i(C)$ for all $i$ and $C$.
    Moreover, $|A_i\cap D|\le N_d-1$ for every hypersurface $D$ of degree $d$ which is not large.
    Over $\R$ we may also require every $A_i$ to meet every substantial Borel set in continuum many points.
\end{theorem}

For example, a single subset of the real plane can meet each line twice, each nondegenerate conic with a real point five times, and each irreducible cubic nine times.
In general it meets each irreducible curve of degree $e$ with infinitely many real points in $e(e+3)/2$ points.
An odd degree curve has infinitely many real points, as one sees by restricting its polynomial to parallel lines in a direction where the leading form is nonzero.
There is a subset of $\Q^2$ with the same property for all irreducible curves over $\Q$ with infinitely many rational points.
At the least values polynomial interpolation also tells us which points we may prescribe in advance.

\begin{corollary}\label{cor:interpolation}
    Take $q_i(C)=N_{\deg C}-1$ for every $i$ and every large $C$ in Theorem \ref{thm:main}.
    For each $d\ge1$ and any $N_d$ distinct points of one part, arbitrary values in $K$ at these points determine a unique polynomial in $\Pd_d$.

    Let $E_i\subset K^n$, $i\in I$, be pairwise disjoint with $|\bigcup_i E_i|<|K|$.
    There is such a partition with $E_i\subset A_i$ for all $i$ if and only if, for every $i$ and $d\ge1$, the evaluations at the points of every subset of $E_i$ of size at most $N_d$ are linearly independent on $\Pd_d$.
\end{corollary}

The bound \eqref{eq:q} cannot be lowered for numbers that depend only on the degree.

\begin{theorem}\label{thm:sharp}
    Let $K$ be $\R$ or an algebraically closed field.
    \begin{enumerate}
        \item If $A\subset K^n$ is not contained in the zero set of a nonzero polynomial, then for every $d\ge1$ there is a large hypersurface $D$ of degree $d$ with $|A\cap D|\ge N_d-1$.
        \item Let $(n_e)_{e\ge1}$ be a sequence of nonzero cardinals.
        There is a set which meets every large hypersurface of degree $e$ in exactly $n_e$ points, for all $e\ge1$, if and only if $N_e-1\le n_e\le |K|$ for all $e$.
    \end{enumerate}
\end{theorem}

In a partition into translates the intersection numbers of all parts are determined by those of one part.
For a function $q$ on the large real hypersurfaces write $q_h(C)=q(C-h)$.
Thus $q_h=q$ for all $h$ in a group $H$ precisely when $q$ is invariant under translation by $H$.

\begin{theorem}\label{thm:translates}
    Let $L$ be a dense additive subgroup of $\R$ with $|L|=|\R/L|=2^{\aleph_0}$ and let $H=L^n$.
    For each large hypersurface $C$ in $\R^n$ let $q(C)$ be a cardinal with $N_e-1\le q(C)\le2^{\aleph_0}$, $e=\deg C$.
    Then there is $A\subset\R^n$ such that
    $$
        \R^n=\bigsqcup_{h\in H}(A+h),\qquad |(A+h)\cap C|=q_h(C)
    $$
    for all $h\in H$ and all large $C$, and every $A+h$ meets every substantial Borel set in continuum many points.
\end{theorem}

Such groups $L$ exist.
One can take the linear span over $\Q$ of a suitable half of a Hamel basis.
Each $A+h$ has full outer measure in every Borel set, since any positive measure Borel set missed by $A+h$ would contradict the theorem.
Each translate and its complement meet every nonmeager Borel set as well.
Thus no translate is Lebesgue measurable or has the Baire property.

\subsection{Distances}
For $x,y\in\R^n$ write $|xy|$ for their Euclidean distance.
If a set $B$ meets every hyperplane and $x,y\in B$ are distinct, then some $u\in B$ lies on their perpendicular bisector.
Thus $|xu|=|yu|$ is realized by two distinct pairs.
The constant multiplicity one is therefore impossible.
Also, if $B$ realizes a distance $r$ only twice, a sphere of radius $r$ centered in $B$ can contain at most two points of $B$.
For this reason we treat spheres separately, always taking their radii to be positive.

\begin{theorem}\label{thm:distances}
    Let $H=L^n$ be as in Theorem \ref{thm:translates}.
    For each $r>0$ prescribe a cardinal $2\le m(r)\le2^{\aleph_0}$.
    For each large real hypersurface $C$ prescribe a cardinal $q(C)\le2^{\aleph_0}$ with
    $$
        q(C)\ge
        \begin{cases}
            n+1 &\text{if $C$ is a sphere},\\
            N_e-1 &\text{otherwise, where $e=\deg C$}.
        \end{cases}
    $$
    There is a partition of $\R^n$ into translates $B=A+h$, $h\in H$, each meeting every substantial Borel set in continuum many points and satisfying the following conditions.
    \begin{enumerate}
        \item $|B\cap C|=q_h(C)$ for every large hypersurface $C$ other than a sphere.
        \item If $C$ is a sphere with center $z$, then $|B\cap C|=q_h(C)$ for $z\notin B$ and $|B\cap C|\le2$ for $z\in B$.
        \item Every distance $r>0$ is realized by exactly $m(r)$ unordered pairs of points of $B$.
    \end{enumerate}
    More precisely, for each $r$ we may prescribe any cardinal decomposition
    $$
        m(r)=2\lambda_r+\mu_r,\qquad \lambda_r\ge1 .
    $$
    The graph on $B$ joining points at distance $r$ can be required to have, apart from isolated vertices, exactly $\lambda_r$ paths of length two and $\mu_r$ single edges as its connected components.

    If $m(r)=2$ for all $r$, then for all distinct $x,y\in B$ the sets of positive distances from $x$ and $y$ to points of $B$ have exactly $q_h(P)+1$ common elements, where $P$ is the perpendicular bisector of $x$ and $y$.
\end{theorem}

In this variant the lower bounds are again sharp.
If the prescribed counts are constant on the nonspherical hypersurfaces of each degree, constant on spheres with center outside the set and constant over all positive distances, then all three lower bounds are necessary for positive counts.
Here we retain the upper bound of two on spheres with center in the set.

For instance, take $m(r)=2$ for all $r$ and the least allowed values of $q$.
Every hyperplane contains $n$ points of each part, and any two points in one part have exactly $n+1$ common distances within that part.

\subsection{Related work}
There is a large literature on sets with a fixed number of points on every line, see \cite{Mau1998,ChKnSu2009,BrMiSu2014,BiGlRaZe2013} and the references there.
White \cite[Corollary~2.2]{Wh1968} prescribes finite intersection numbers for congruent copies of finitely many plane sets under a countability condition on the copies through a given tuple.
Bienias, G\l\k{a}b, Ra\l owski and \.Zeberski \cite[Theorem~2.2]{BiGlRaZe2013} obtain two-point sets which are completely nonmeasurable with respect to a given ideal, including the null or the meager ideal.
Beraia \cite{Be2026Maz} studies sets with the same number of points on all lines, or on all circles, whose intersection with one given algebraic curve is large.
In our results the numbers are prescribed on all curves at once.
For distances, Davies \cite{Da1972} proved that the continuum hypothesis is equivalent to the existence of a partition of the plane into countably many sets in which no distance is repeated.
We use $2^{\aleph_0}$ parts and work in ZFC.

The recursion below follows the classical scheme.
Our argument uses the invariant in Definition \ref{def:regular}.
It controls only points on a common irreducible hypersurface, and it is preserved because of a short dimension count.

\section{Large hypersurfaces}

Put $\kappa=|K|$.

\begin{lemma}\label{lem:avoid}
    Let $S_1,\dots,S_m\subset K$ be sets of cardinality $\kappa$ and let $\F$ be a family of fewer than $\kappa$ nonzero polynomials in $m\ge1$ variables over $K$.
    Then there is $x\in S_1\times\dots\times S_m$ with $f(x)\ne0$ for all $f\in\F$.
\end{lemma}

\begin{proof}
    A family of fewer than $\kappa$ finite sets does not cover a set of cardinality $\kappa$, both for countable and for uncountable $\kappa$.
    This gives the case $m=1$.
    For $m>1$ write each $f\in\F$ as a polynomial in $x_m$ and choose a nonzero coefficient $g_f$ in $K[x_1,\dots,x_{m-1}]$.
    By induction there is $x'\in S_1\times\dots\times S_{m-1}$ with $g_f(x')\ne0$ for all $f$.
    Then the polynomials $f(x',\cdot)$ are nonzero, and we choose $x_m$ by the first case.
\end{proof}

Suppose that $c$ is irreducible, that $c$ depends on $x_n$, and that $f$ is not divisible by $c$.
By Gauss' lemma $c$ and $f$ are relatively prime as polynomials in $x_n$ over the field of rational functions in $x_1,\dots,x_{n-1}$.
So the resultant
\begin{equation}\label{eq:res}
    \rho_f=\Res_{x_n}(c,f)\in K[x_1,\dots,x_{n-1}]
\end{equation}
is not zero.
It belongs to the ideal generated by $c$ and $f$.
Hence $\rho_f(x')=0$ whenever $x=(x',x_n)$ is a common zero of $c$ and $f$.

\begin{lemma}\label{lem:large}
    Let $C$ be a hypersurface given by $c$.
    \begin{enumerate}
        \item If $n=2$, then $C$ is large if and only if $|C|=\kappa$.
        \item If $K$ is countable, then $C$ is large if and only if every polynomial vanishing on $C$ is divisible by $c$.
        \item If $K$ is algebraically closed, then $C$ is large.
        \item If $K=\R$, then $C$ is large if and only if $\nabla c(a)\ne0$ for some $a\in C$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    (1) We show that a polynomial $f$ which is not divisible by $c$ has only finitely many zeros on $C$.
    If $c$ depends on both variables, then by \eqref{eq:res}, applied to each of them, both coordinates of a common zero of $c$ and $f$ are roots of fixed nonzero polynomials.
    If $c$ depends only on $x_2$, say, and $C\ne\emptyset$, then $c$ is a multiple of $x_2-b$ for some $b\in K$.
    Then $f(\cdot,b)\ne0$, and $f$ has finitely many zeros on $C$.
    So $C$ is large if $|C|=\kappa$.
    If $|C|<\kappa$, we can cover each $a\in C$ by a line through $a$ different from $C$.

    (2) For a finite family $\F$ we have $\bigcup_{f\in\F}Z(f)=Z(\prod_{f\in\F}f)$, and since $c$ is prime, the product is divisible by $c$ only if one of the factors is.

    (3) We may assume that $c$ depends on $x_n$.
    Let $\F$ be a family of fewer than $\kappa$ polynomials not divisible by $c$, and let $g$ be the leading coefficient of $c$ as a polynomial in $x_n$.
    By Lemma \ref{lem:avoid} there is $x'\in K^{n-1}$ with $g(x')\ne0$ and $\rho_f(x')\ne0$ for $f\in\F$.
    The polynomial $c(x',\cdot)$ has a root $x_n$, and $(x',x_n)\in C$ belongs to no $Z(f)$.

    (4) If $\nabla c=0$ on $C$, then $C\subset Z(\partial c/\partial x_j)$ for some $j$ such that this derivative is not zero, and it is not divisible by $c$ because its degree is smaller.
    Conversely, let $\partial c/\partial x_n(a)\ne0$, say, and take a family $\F$ as in (3).
    By the implicit function theorem there are open intervals $J_1,\dots,J_{n-1}$ such that for every $x'\in J_1\times\dots\times J_{n-1}$ there is $x_n$ with $(x',x_n)\in C$.
    By Lemma \ref{lem:avoid} we can choose $x'$ in this box with $\rho_f(x')\ne0$ for all $f\in\F$.
    Then any point of $C$ above $x'$ avoids all the sets $Z(f)$.
\end{proof}

For Theorems \ref{thm:translates} and \ref{thm:distances} we also have to avoid cosets of $H$.
Let $\cc=2^{\aleph_0}$.

\begin{lemma}\label{lem:real}
    Let $H=L^n$ be as in Theorem \ref{thm:translates}, let $T\subset\R^n$ with $|T|<\cc$, and let $\F$ be a family of fewer than $\cc$ polynomials.
    \begin{enumerate}
        \item If $C$ is a large hypersurface and no $f\in\F$ is divisible by $C$, then there is $p\in C\setminus(T+H)$ with $f(p)\ne0$ for all $f\in\F$.
        \item If $B\subset\R^n$ is a substantial Borel set and $0\notin\F$, then there is $p\in B\setminus(T+H)$ with $f(p)\ne0$ for all $f\in\F$.
        \item If $x\in\R^n$ and $0\notin\F$, then there is $p\in x+H$ with $f(p)\ne0$ for all $f\in\F$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    Let $T_1$ be the set of first coordinates of points of $T$.
    A point with first coordinate outside $T_1+L$ is not in $T+H$, and the same is true for other coordinates.

    (1) By symmetry we may use the box $J_1\times\dots\times J_{n-1}$ from the proof of Lemma \ref{lem:large}(4).
    Each coset of $L$ is dense, so the interval $J_1$ meets all $\cc$ cosets, and $S_1=J_1\setminus(T_1+L)$ has cardinality $\cc$.
    We apply Lemma \ref{lem:avoid} to the polynomials $\rho_f$ and to the sets $S_1,J_2,\dots,J_{n-1}$.

    (2) First let $E\subset\R$ be a substantial Borel set.
    Then $E-E$ contains an interval by the theorems of Steinhaus and Pettis, so $E-E$ meets $\cc$ cosets of $L$.
    If $E$ meets only $\lambda$ cosets, then $E-E$ meets at most $\lambda^2$ cosets, and therefore $\lambda=\cc$.
    So $|E\setminus(T_1+L)|=\cc$.

    Now we prove by induction on $n$ that $p$ can be chosen with first coordinate outside $T_1+L$.
    For $n=1$ we remove from $B\setminus(T_1+L)$ fewer than $\cc$ zeros.
    For $n>1$ there is a substantial Borel set $E\subset\R$ such that every section $B_{x_1}$ with $x_1\in E$ is substantial.
    In the positive measure case use Fubini's theorem to take the set of parameters with sections of positive measure.
    In the nonmeager case $B$ is comeager in some open box, and the Kuratowski--Ulam theorem gives a dense $G_\delta$ set in the first interval on which the sections are comeager in the remaining box.
    For each $f\in\F$ there are only finitely many $x_1$ with $f(x_1,\cdot)=0$.
    We choose $x_1\in E\setminus(T_1+L)$ different from all these numbers, and we apply the induction hypothesis with $T=\emptyset$ to $B_{x_1}$ and the polynomials $f(x_1,\cdot)$.

    (3) We apply Lemma \ref{lem:avoid} to the sets $x_j+L$, $j=1,\dots,n$.
\end{proof}

\section{Regular sets}

For a finite set $W\subset K^n$ let $\Pd_d(W)=\{f\in\Pd_d:f|_W=0\}$.
We say that $W$ is \emph{$d$-independent} if the evaluations at the points of $W$ are linearly independent functionals on $\Pd_d$, that is, if $\dim\Pd_d(W)=N_d-|W|$.
Subsets of $d$-independent sets are $d$-independent.

\begin{definition}\label{def:regular}
    A set $A\subset K^n$ is \emph{regular} if for every hypersurface $D$, $d=\deg D$, every subset of $A\cap D$ with at most $N_d-1$ elements is $d$-independent.
\end{definition}

The empty set and sets with one point are regular, and the union of a chain of regular sets is regular.
Note that $A\cap D$ may have more than $N_d-1$ points.
If it has at least $N_d-1$ points, then these points determine $D$ among the hypersurfaces of degree $d$, since for $W\subset A\cap D$ with $|W|=N_d-1$ the space $\Pd_d(W)$ is one-dimensional.

Let $A$ be regular, $|A|<\kappa$, and let $C$ be a hypersurface.
For each finite $W\subset A$ we choose a polynomial $f_W$ of the least possible degree among all polynomials which vanish on $W$ and are not divisible by $C$.
For each point of $W$ we may take an affine linear polynomial vanishing there and not divisible by $C$, since $n\ge2$.
Their product works, with the empty product interpreted as one.
Let $\F_C(A)$ be the set of all $f_W$.
Similarly, let $\F(A)$ be the set of polynomials obtained in the same way with the condition ``not divisible by $C$'' replaced by ``nonzero''.
Both families have fewer than $\kappa$ elements.

\begin{lemma}\label{lem:step}
    Let $A$ be regular with $|A|<\kappa$.
    Suppose that either $p\in C\setminus A$ for a hypersurface $C$ and $f(p)\ne0$ for all $f\in\F_C(A)$, or $p\in K^n\setminus A$ and $f(p)\ne0$ for all $f\in\F(A)$.
    Then $A\cup\{p\}$ is regular.
    Moreover, $|A\cap D|\le N_d-2$ for every hypersurface $D$ of degree $d$ which contains $p$, except possibly for $D=C$ in the first case.
\end{lemma}

\begin{proof}
    Consider the first case.
    Let $W\subset A$ be finite and $d\ge1$.
    If $\Pd_d(W)$ contains a polynomial not divisible by $C$, then $\deg f_W\le d$, so
    \begin{equation}\label{eq:dich}
        f_W\in\Pd_d(W)\quad\text{and}\quad f_W(p)\ne0 .
    \end{equation}

    Let $D$ be a hypersurface of degree $d$ with $p\in D$, and let $W\subset A\cap D$ with $|W|\le N_d-2$.
    We show that $W\cup\{p\}$ is $d$-independent.
    The set $W$ is $d$-independent, so otherwise all elements of $\Pd_d(W)$ vanish at $p$.
    By \eqref{eq:dich} they are divisible by $C$.
    As $\Pd_d(W)$ contains the polynomial of $D$, we get $D=C$.
    But then $\Pd_d(W)$ consists of polynomials of degree at most $d=\deg C$ divisible by $C$, so its dimension is $1$, while $\dim\Pd_d(W)=N_d-|W|\ge2$.
    This contradiction shows that $A\cup\{p\}$ is regular.

    Let $D\ne C$, $p\in D$, and suppose that there is $W\subset A\cap D$ with $|W|=N_d-1$.
    Then $\Pd_d(W)$ is spanned by the polynomial of $D$, which is not divisible by $C$.
    By \eqref{eq:dich}, $f_W$ is a multiple of this polynomial and $f_W(p)\ne0$, contrary to $p\in D$.

    The second case is the same, except that $\Pd_d(W)\neq\{0\}$ for $|W|\le N_d-1$ implies \eqref{eq:dich} at once.
\end{proof}

\section{Proofs of the existence theorems}

\begin{proof}[Proof of Theorem \ref{thm:main}]
    We identify cardinals with initial ordinals.
    There are $\kappa$ hypersurfaces.
    We list the points $x\in K^n$ and the pairs $(i,C)$ with $i\in I$ and $C$ large in a sequence of length $\kappa$, repeating every task $\kappa$ times.
    For $K=\R$ we also include all pairs $(i,B)$ with $B$ a substantial Borel set, with the same repetitions.
    There are at most continuum many Borel sets.
    We construct increasing families of pairwise disjoint regular sets $A_i^\alpha$, $\alpha\le\kappa$, starting with empty sets, taking unions at limit steps, and adding at most one point to one of the sets at each step.
    So at step $\alpha<\kappa$ fewer than $\kappa$ points have been used.

    Suppose that the task at step $\alpha$ is a point $x$.
    If $x$ is not in any of the sets, we choose $i$ with $A_i^\alpha=\emptyset$ and add $x$ to $A_i^\alpha$.
    Suppose that the task is $(i,C)$.
    If $|A_i^\alpha\cap C|<q_i(C)$, we add to $A_i^\alpha$ a point $p\in C$ which has not been used and satisfies $f(p)\ne0$ for all $f\in\F_C(A_i^\alpha)$.
    Such a point exists because $C$ is large.
    Indeed, each used point is a zero of a polynomial of degree one which is not divisible by $C$.
    By Lemma \ref{lem:step} the new set is regular.

    In a task $(i,B)$ we add an unused point in $B$ avoiding the zeros of $\F(A_i^\alpha)$.
    For each used point add the equation of a hyperplane through that point to the excluded polynomials.
    Then apply Lemma \ref{lem:real}(2) with $T=\emptyset$.
    This preserves regularity by Lemma \ref{lem:step} and yields continuum many points in every required Borel intersection.

    Let $A_i=A_i^\kappa$.
    These sets form a partition of $K^n$.
    Let $D$ be a hypersurface of degree $d$.
    By Lemma \ref{lem:step}, whenever a point of $D$ is added to $A_i^\alpha$ in a task different from $(i,D)$, the set $A_i^\alpha\cap D$ has at most $N_d-2$ points before this step.
    This is also true when the first point is added to an empty set, since $N_d\ge n+1\ge3$.
    If $D$ is not large, this gives $|A_i\cap D|\le N_d-1$.
    If $D$ is large, then in all cases a point of $D$ is added only when the number of points of $A_i^\alpha\cap D$ is smaller than $q_i(D)$.
    In the order of their addition, the points of $A_i\cap D$ form a well-ordered set all of whose proper initial segments have fewer than $q_i(D)$ elements, so $|A_i\cap D|\le q_i(D)$.
    If this inequality were strict, a point would have been added in each of the $\kappa$ tasks $(i,D)$, and we would get $|A_i\cap D|=\kappa\ge q_i(D)$, a contradiction.

    We may start with any pairwise disjoint regular sets $E_i$ whose union has size less than $\kappa$, provided that they respect all the required upper bounds, including those for hypersurfaces which are not large.
    Indeed, fewer than $\kappa$ points are still in use at each stage $\alpha<\kappa$, so a fresh part is always available.
    In counting points on $D$, order the initial points first in the order of their cardinality.
    If the bound is already attained, the construction adds no more points there.
\end{proof}

If $K$ is countable, only finitely many points have been used at every step, and no form of the axiom of choice is needed, since $K[x_1,\dots,x_n]$ is countable.

\begin{proof}[Proof of Corollary \ref{cor:interpolation}]
    It suffices to show that a nonzero $f\in\Pd_d$ cannot vanish at $N_d$ points of $A_i$.
    First we note that
    \begin{equation}\label{eq:sum}
        N_a+N_b\le N_{a+b},\qquad a,b\ge1 .
    \end{equation}
    The space $\Pd_{a+b}$ contains the monomials of degree at most $a$, the products of $x_1^a$ with the nonconstant monomials of degree at most $b$, and the monomial $x_2^{a+b}$, and all these monomials are different.
    So $(N_a-1)+(N_b-1)<N_{a+b}-1$.
    If $f$ is not constant and has the irreducible factors $D_1,\dots,D_k$ of degrees $d_1,\dots,d_k$, then $f$ has at most $\sum_j(N_{d_j}-1)\le N_d-1$ zeros in $A_i$ by Theorem \ref{thm:main}.
    The evaluation map at $N_d$ points is therefore injective, hence bijective by dimension.

    Each part is infinite since it meets every hyperplane $x_1=t$.
    Thus any set of at most $N_d$ points in it extends to one of size $N_d$, proving necessity of the independence condition.
    Conversely, that condition makes each $E_i$ regular.
    No hypersurface of degree $d$ can contain $N_d$ of its points, as its equation would contradict independence.
    We may therefore start the construction with the $E_i$ as above.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:translates}]
    Now $K=\R$ and $\kappa=\cc$.
    We construct one increasing sequence of regular sets $A^\alpha$, whose points belong to different cosets of $H$.
    The tasks are the points $x\in\R^n$, the substantial Borel sets $B$, and the large hypersurfaces $C$, each of them repeated $\cc$ times in a sequence of length $\cc$.

    If the task is $x$ and $A^\alpha\cap(x+H)=\emptyset$, we add a point $p\in x+H$ with $f(p)\ne0$ for $f\in\F(A^\alpha)$.
    At every task $B$ we add such a point $p\in B\setminus(A^\alpha+H)$.
    If the task is $C$ and $|A^\alpha\cap C|<q(C)$, we add a point $p\in C\setminus(A^\alpha+H)$ with $f(p)\ne0$ for $f\in\F_C(A^\alpha)$.
    These choices are possible by Lemma \ref{lem:real}.
    The resulting set $A$ has exactly one point in each coset of $H$, so the sets $A+h$ form a partition of $\R^n$.
    As in the proof of Theorem \ref{thm:main}, $|A\cap C|=q(C)$ for all large $C$.
    Finally, $|(A+h)\cap C|=|A\cap(C-h)|=q_h(C)$, and $(A+h)\cap B$ has cardinality $\cc$ because $A\cap(B-h)$ does.
\end{proof}

\section{Optimality}\label{sec:optimal}

\begin{proof}[Proof of Theorem \ref{thm:sharp}]
    (1) We choose points $a_1,a_2,\dots,a_{N_d-1}$ of $A$ successively so that for each $e$ with $1\le e\le d$ every set of at most $N_e$ of them is $e$-independent.
    Suppose that $a_1,\dots,a_k$ have been chosen.
    For every such $e$ and every $W\subset\{a_1,\dots,a_k\}$ with $|W|<N_e$ we take a nonzero polynomial $g_{W,e}\in\Pd_e(W)$.
    By assumption $A$ is not contained in the zero set of the product of these polynomials, and we choose $a_{k+1}\in A$ outside this set.
    Then $W\cup\{a_{k+1}\}$ is $e$-independent whenever $W$ is $e$-independent and $|W|<N_e$.

    Let $U=\{a_1,\dots,a_{N_d-1}\}$.
    By construction, for $1\le e\le d$ a nonzero polynomial of degree at most $e$ has at most $N_e-1$ zeros in $U$.
    The space $\Pd_d(U)$ is spanned by one polynomial $g$.
    If $\deg g<d$, then $x_1g$ would also belong to this space, so $\deg g=d$.
    If $g=ab$ with $\deg a,\deg b\ge1$, then $|U|\le(N_{\deg a}-1)+(N_{\deg b}-1)<N_d-1$ by \eqref{eq:sum}, a contradiction.
    So $g$ defines a hypersurface $D$ of degree $d$, and $U\subset A\cap D$.
    If $K$ is algebraically closed, $D$ is large.
    If $K=\R$ and $D$ is not large, then $d\ge2$ and by Lemma \ref{lem:large}(4) there is a nonzero partial derivative of $g$ which vanishes on $U$.
    Its degree is at most $d-1$, so $|U|\le N_{d-1}-1<N_d-1$, a contradiction.

    (2) Sufficiency follows from Theorem \ref{thm:main}, and the upper bound is immediate.
    For the lower bound suppose $A$ meets every large hypersurface.
    Over $\R$ every open ball contains a sphere of positive radius, which is large.
    Thus $A$ is dense, and a polynomial vanishing on $A$ is zero.
    Over an algebraically closed field, if a nonconstant polynomial $g$ vanished on $A$, any irreducible factor of $g-1$ would give a large hypersurface disjoint from $A$.
    In either case (1) gives $n_d\ge N_d-1$ for each $d$.
\end{proof}

\begin{remark}
    Over these two kinds of fields the first conclusion of Corollary \ref{cor:interpolation} holds for any set with the minimal intersection numbers on all large hypersurfaces.
    Indeed, over $\R$ each irreducible factor defining a hypersurface which is not large can be replaced by a nonzero partial derivative vanishing on its real zero set.
    The degree decreases, so repeating the procedure reduces the zero count to large hypersurfaces.
    Over an algebraically closed field all hypersurfaces are large to begin with.
\end{remark}

We give a concrete reason why the extension criterion in Corollary \ref{cor:interpolation} involves independence.
Consider the nine real points
$$
    U=\{(t,t^3):t\in T\},\qquad T=\{1,2,\ldots,8,-36\}.
$$
Their parameters sum to zero, but no nonempty proper subset of $T$ has sum zero.
A nonzero polynomial of degree at most one restricts to a nonzero polynomial in $t$ of degree at most three with no quadratic term.
Likewise, a nonzero polynomial of degree at most two restricts to a nonzero polynomial of degree at most six with no term of degree five.
By the sum of the roots, no three points of $U$ are collinear and no six lie on a conic.
Thus $U$ respects all the upper bounds $e(e+3)/2$.

Nevertheless no further point can be added.
The polynomial $\prod_{s\in T}(t-s)$ has no term of degree eight.
All powers of $t$ of degrees $0,\ldots,7,9$ occur as restrictions of monomials of total degree at most three under $(x,y)=(t,t^3)$.
Hence there is a cubic $g$ with $g(t,t^3)=\prod_{s\in T}(t-s)$.
It is independent of $y-x^3$, so for every point $p$ of the plane some nonzero linear combination of $g$ and $y-x^3$ vanishes there.
This combination vanishes on $U$ and must be an irreducible cubic, since a line and a conic together cover at most seven points of $U$.
The cubic is large by the odd degree observation in the introduction, and for $p\notin U$ it contains ten points of $U\cup\{p\}$.
In particular, the saturated cubics through $U$ cover the whole plane.

The bound of Theorem \ref{thm:sharp} concerns counts constant in each degree.
For instance, in the real plane Theorem \ref{thm:distances} allows three points on every circle with center outside the set while keeping five on every nondegenerate conic with real points that is not a circle.

\section{Distances}

We first adapt the regularity condition to spheres in $\R^n$.
Write $S(z,r)=\{x:|xz|=r\}$ for $r>0$.
Its equation is irreducible, since the positive definite leading form $\sum_j x_j^2$ cannot be a product of two real linear forms for $n\ge2$.
All its points are smooth.
The equations of spheres belong to the space
$$
    V=\operatorname{span}\{1,x_1,\ldots,x_n,x_1^2+\cdots+x_n^2\},
    \qquad \dim V=n+2 .
$$
For each sphere $S$ require that the evaluations on $V$ at any subset of $A\cap S$ of size at most $n+1$ be independent.
We call this condition $(*)$.
It is preserved under increasing unions, just as regularity is.

\begin{lemma}\label{lem:sphere}
    Suppose $|A|<\cc$ and $A$ satisfies $(*)$.
    In either case of Lemma \ref{lem:step} we may exclude the zero sets of fewer than $\cc$ additional nonzero polynomials so that $A\cup\{p\}$ satisfies $(*)$.
    In the case of a prescribed hypersurface $C$ none of the additional polynomials is divisible by $C$.
    For every sphere $S$ containing $p$ we then have $|A\cap S|\le n$, except possibly for $S=C$ in the prescribed case.
\end{lemma}

\begin{proof}
    For each finite $W\subset A$ put $V(W)=\{f\in V:f|_W=0\}$.
    Whenever possible choose one nonzero member of $V(W)$, not divisible by $C$ in the prescribed case, and exclude its zero set.
    Consider $W\subset A\cap S$ with $|W|\le n$ and $p\in S$.
    We have $\dim V(W)\ge2$, and the equation of $S$ belongs to $V(W)$.
    If no choice were possible, this equation would be divisible by $C$, hence $C=S$.
    But the only multiples of that equation in $V$ are its scalar multiples.
    Thus some member of $V(W)$ does not vanish at $p$, proving independence on $W\cup\{p\}$.
    If $|W|=n+1$, then $V(W)$ is spanned by the equation of $S$, by $(*)$.
    Unless $S=C$ we would have excluded $S$ itself.
\end{proof}

We describe how distances can first appear.
For a current set $A$ denote the set of its positive distances by $\Delta(A)$.
In addition to Lemmas \ref{lem:step} and \ref{lem:sphere}, exclude the following hypersurfaces.
\begin{itemize}
    \item all perpendicular bisectors of distinct pairs in $A$,
    \item all spheres $S(a,s)$ with $a\in A$ and $s\in\Delta(A)$.
\end{itemize}
If a point has to be chosen on a specified large hypersurface $C$, omit $C$ itself from this list.
Call a choice satisfying these requirements \emph{generic}.
All lists have size less than $\cc$.
Lemma \ref{lem:real} permits a generic choice in a new coset on $C$ or in a substantial Borel set, as well as a generic choice without a hypersurface constraint in a specified unused coset.
We may also avoid fewer than $\cc$ further hypersurfaces distinct from the prescribed one.

\begin{lemma}\label{lem:edges}
    Let $p$ be added generically to $A$.
    \begin{enumerate}
        \item If $|pa|$ for some $a\in A$ belongs to $\Delta(A)$, the prescribed hypersurface must be $S(a,|pa|)$.
        \item For each $s>0$ at most two points of $A$ have distance $s$ from $p$.
        If there are two, the prescribed hypersurface is their perpendicular bisector.
    \end{enumerate}
\end{lemma}

\begin{proof}
    The first assertion follows from the excluded spheres.
    If $|pa|=|pb|$ for distinct $a,b\in A$, their bisector must be the prescribed hypersurface.
    A third point at the same distance would have to be a second reflection of $a$ in that hyperplane.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:distances}]
    We construct a transversal of $H$ as in Theorem \ref{thm:translates}, making all choices generically and using distinct cosets.
    For each $r$ fix a set of $\lambda_r$ labels for paths of length two and a disjoint set of $\mu_r$ labels for single edges.
    Designate one path label for each $r$ as the first.
    Such a decomposition of $m(r)$ always exists, since one can set aside two elements of a set of size $m(r)$ and use one edge for each remaining element.

    In a list of length $\cc$ include the point, Borel and hypersurface tasks of Theorem \ref{thm:translates}, each $\cc$ times.
    Also include one task for each distance and each of its labels, exactly once.
    For each distance put its designated label first among its labels, by swapping two entries if necessary.
    These swaps involve disjoint sets of positions for different distances.
    Each task adds at most three points, so at every stage before $\cc$ the current set $A$ has size less than $\cc$.

    Perform the point and Borel tasks as before.
    On a large hypersurface $C$ other than a sphere add one point if $|A\cap C|<q(C)$.
    For a sphere $C=S(z,r)$, if $z+H$ is unused, first choose a representative of that coset different from $z$.
    This is possible by avoiding one extra hyperplane through $z$.
    If $z\in A$ after this choice, skip the rest of the task.
    Otherwise $z$ will never be selected, and we add a point of $C$ if $|A\cap C|<q(C)$.

    At all these steps Lemma \ref{lem:edges} shows that every newly formed distance was absent immediately before the point was added.
    Indeed, no prescribed sphere has its center in the current set.
    Each such distance starts with just one edge or with two edges meeting at the new point.

    For the distance tasks we use two operations at radius $r$.
    \begin{enumerate}
        \item To start a new component, choose a generic point $a$ off every sphere $S(b,r)$ with $b$ already chosen.
        Then add a generic point of $S(a,r)$ off every $S(b,r)$ with $b\ne a$ already chosen.
        This gives a new single edge disjoint from all earlier edges at distance $r$.
        \item To turn a single edge into a path, choose one of its endpoints $a$ and add a generic point of $S(a,r)$ off every $S(b,r)$ with $b\ne a$ already chosen.
        The new vertex has exactly one neighbor at distance $r$.
    \end{enumerate}
    Both operations are possible by the generic choice rule.
    In either operation all distances other than $r$ created at each addition are new and occur just once at that addition, by Lemma \ref{lem:edges}.
    In particular, a task for one distance cannot add an edge at another distance that has already occurred.

    At the designated task for $r$, the graph at distance $r$ therefore has at most one nontrivial component, either a single edge or a path of length two.
    If the graph has no edges, start a new component and turn its edge into a path.
    If there is a single edge, complete it to a path.
    An existing path requires no action.
    In all cases this accounts for the designated path.
    For each later label start a new component and turn it into a path exactly when the label calls for one.
    This realizes the prescribed components even for infinite cardinals, since after the first task only the remaining labels for $r$ can change its edge set.

    Let $A$ now be the final transversal.
    For large hypersurfaces other than spheres, Lemma \ref{lem:step} gives the required counts as in Theorem \ref{thm:main}.
    Each sphere centered in $A$ contains at most two points of $A$ by the degree bound in the distance graph.
    A sphere $C$ centered outside $A$ is never the prescribed sphere of a distance task.
    By Lemma \ref{lem:sphere}, a point can be added to it outside its own task only when it has at most $n$ points, fewer than $q(C)$.
    The repeated tasks for $C$ therefore give $|A\cap C|=q(C)$ by the same initial segment argument as before.
    The Borel intersections and all assertions for $A+h$ follow as in Theorem \ref{thm:translates}, since translation preserves distances.

    Finally suppose $m(r)=2$ for all $r$.
    The two pairs realizing any given distance have a common endpoint.
    Let $x,y\in B$ be distinct and let $P$ be their perpendicular bisector.
    The distance $|xy|$ is common to $x$ and $y$.
    If $|xu|=|yv|\ne |xy|$ is another positive common distance with $u,v\in B$, the pairs are distinct and their common endpoint must be $u=v\in P$.
    Conversely, every $u\in B\cap P$ gives a common distance.
    These distances are distinct from each other and from $|xy|$, since otherwise some distance would occur at least three times.
    This gives $|B\cap P|+1=q_h(P)+1$ common distances.
\end{proof}

We finish by verifying sharpness in this variant.
Let $B$ satisfy the requirements with positive constant counts for each of the classes specified after Theorem \ref{thm:distances}.
The perpendicular bisector argument in the introduction forces distance multiplicity at least two.
The set $B$ is dense, since an open ball disjoint from $B$ would contain a smaller sphere centered outside $B$.
In particular $B$ contains $n+1$ affinely independent points.
Their circumsphere must be centered outside $B$, as $n+1>2$.
Hence the prescribed exterior sphere count is at least $n+1$.

For degrees other than two, Theorem \ref{thm:sharp}(1) gives the bound on nonspherical hypersurfaces.
For degree two perform the same selection of $N_2-1$ points, requiring in addition that the first $n+2$ evaluations be independent on $V$.
There is room to do this since $N_2-1\ge n+2$.
At each of the first $n+2$ choices, also avoid the zero set of one nonzero member of $V$ vanishing on the earlier points.
Density permits this extra exclusion.
The resulting irreducible quadric cannot be a sphere, since no nonzero polynomial in $V$ vanishes at all the selected points.
This proves the remaining bound.

\section{Questions}

The definability of our sets is not considered here.
For the classical problem of a Borel set meeting each line in two points, see Mauldin \cite{Mau1998} and \cite{BiGlRaZe2013}.

\begin{question}
    Is there a Borel set $A\subset\R^2$ and a number $e\ge2$ such that all irreducible curves of degree $e$ with infinitely many real points meet $A$ in the same finite nonzero number of points?
\end{question}

Theorem \ref{thm:sharp} describes the constant values.
For functions $q$ which are not constant on curves of the same degree, smaller values are possible on some curves.

\begin{question}
    For which functions $q$ on the set of large curves in $\R^2$ is there a set $A$ with $|A\cap C|=q(C)$ for all $C$?
\end{question}

\begin{question}
    What are the possible sequences $(n_e)$ in Theorem \ref{thm:sharp}(2) for plane curves over $\Q$?
\end{question}

The proof of Theorem \ref{thm:sharp}(1) produces a curve through a finite set of rational points when applied over $\Q$.
For the curve to be large it must have infinitely many rational points.
By Faltings' theorem this forces its geometric genus to be at most one.

\end{document}